\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\title{EFX allocations for three types of goods:\\ exact certificates for four agents up to 15 goods,\\
five agents up to 12 goods and six agents up to 10 goods}
\author{Tohid Atashbar\thanks{International Monetary Fund. The views expressed in this paper are
those of the author and do not necessarily represent the views of the IMF, its Executive Board, or
IMF management.}}
\date{Version v1.1, 30 November 2026.}
\hypersetup{pdfauthor={Tohid Atashbar},
  pdftitle={EFX allocations for three types of goods: exact certificates for four agents up to 15 goods, five agents up to 12 goods and six agents up to 10 goods}}

\begin{document}
\maketitle

\begin{abstract}
Whether an allocation of indivisible goods that is envy-free up to any good (EFX) always exists for
additive valuations is open for four or more agents. A natural restricted case, posed by Gorantla,
Marwaha and Velusamy and again by Davidiuk, Dementiev, Ignatiev and Sagunov, is the one in which the
goods come in three types, all copies of a type being identical for every agent. We report a
computer-assisted result for fixed sizes: for four agents and at most 15 goods, for five agents and
at most 12 goods, and for six agents and at most 10 goods, of at most three types, an EFX allocation
exists for every profile of nonnegative real additive valuations, in the strong form in which any good
of the envied bundle may be removed. The proof is a set of 186 certificates, one for each number of
agents and each way of splitting the goods into three types, produced by an exact branch-and-bound procedure over products of polyhedral cones and
accepted by two checkers that share no code, use different methods and work in exact integer
arithmetic. The same procedure, applied to chores, finds the counterexample of He and Tao without
being given it. We do not prove existence for arbitrary numbers of goods; we describe what a proof
would need and where a counterexample would have to lie. The result is certified by exact arithmetic
and re-verified by an independently written program; it has not yet been peer reviewed.
\end{abstract}

\section{The question}

There are $n$ agents and a finite set of indivisible goods. Agent $i$ has an additive valuation
$v_i\ge 0$. An allocation is a partition $(X_1,\dots,X_n)$ of all the goods. It is \emph{EFX} in the
strong form (often written EFX$_0$) if
\[
  v_i(X_i)\ \ge\ v_i(X_j)-v_i(g)\qquad\text{for all } i\ne j \text{ and every good } g\in X_j ,
\]
including goods that agent $i$ values at zero. EFX allocations exist for two agents and for identical
valuations \cite{PR20}, for three additive agents \cite{CGM24}, whenever there are at most $n+3$ goods
\cite{Mah24}, and whenever the agents have at most three distinct valuation functions \cite{HV25}.
For four additive agents existence is known up to nine goods, by solver certificates \cite{AFM26}.
For submodular valuations and for additive chores EFX allocations need not exist
\cite{AMM26,HT26}. For additive goods and four or more agents the question is open.

\paragraph{Types of goods.} Suppose the goods come in $k$ types, with $m_t$ identical copies of type
$t$: every agent assigns the same value to all copies of a type. Gorantla, Marwaha and Velusamy
\cite{GMV23} proved that EFX allocations exist for $k\le 2$ and any number of agents, and list the
case $k\ge 3$ with additive valuations as open. Davidiuk, Dementiev, Ignatiev and Sagunov
\cite{DDIS26} strengthened the two-type result to EFX with Pareto optimality for positive values and
ask, as an open question, whether EFX allocations (and, separately, EFX and Pareto-optimal
allocations) exist for three types of goods. This note concerns EFX existence only; we say nothing
about Pareto optimality.

\section{The result}

\begin{theorem}[computer-assisted]\label{thm:main}
Let the goods be of at most three types, all copies of a type being identical for every agent, and
let the valuations be additive with arbitrary nonnegative real values (zeros, ties and identical
agents allowed).
\begin{enumerate}
\item For four agents and at most $15$ goods there is a complete EFX allocation in the strong form.
\item For five agents and at most $12$ goods there is a complete EFX allocation in the strong form.
\item For six agents and at most $10$ goods there is a complete EFX allocation in the strong form.
\end{enumerate}
\end{theorem}

\paragraph{Status and domain.} The statement is a theorem for \emph{fixed sizes}: for each number of
agents and each multiplicity vector $(m_1,m_2,m_3)$ in the stated range it holds for all profiles of
nonnegative real valuations. It is \emph{certified by exact arithmetic}: for each of the
$102+53+31=186$ pairs of a number of agents and a multiplicity vector $m_1\ge m_2\ge m_3\ge 1$ in the
range (four agents and 3 to 15 goods, five agents and 3 to 12 goods, six agents and 3 to 10 goods)
there is a certificate (Section~\ref{sec:cert}) accepted by two programs that share no code and use
different methods. It is not checked in a proof assistant, and it is not a theorem for arbitrary
numbers of goods.

The remaining instances reduce to these. With one or two goods, give each good to a different agent:
a bundle of one good is not envied once that good is removed. An instance with at least three goods
and only one or two types has a type with at least two copies; calling some of these copies a new
type with the same values (twice, if there is only one type) gives an instance with three nonempty
types and the same goods, and the certificates hold for all profiles, in particular for those in which
two or three types have equal values.

\paragraph{Relation to known results.} Theorem~\ref{thm:main} uses no outside result: every size in
it has its own certificates. Part of the range was known in greater generality. For four agents and
at most nine goods, existence for all additive instances, not only for three types, is the theorem of
Alkassar, Fouz and Mehlhorn \cite{AFM26} (a preprint; solver certificates without proof objects). For
$n$ agents and at most $n+3$ goods, hence for five agents up to eight goods and six agents up to nine,
it is Mahara's theorem \cite{Mah24}, which holds for general valuations. We have not verified these
results; for those sizes our certificates are a separate verification of the three-type case. Not
covered by them, as far as we know: four agents with 10 to 15 goods, five agents with 9 to 12 goods,
and six agents with 10 goods.

\section{Method}

\paragraph{Type counts.} Since copies of a type are interchangeable for every agent, a bundle is a
vector of counts $x\in\Z^3_{\ge 0}$ and an allocation is an $n\times 3$ matrix of counts with column
sums $m=(m_1,m_2,m_3)$. For four agents there are $\prod_t\binom{m_t+3}{3}$ such allocations
($14{,}000$ for $m=(4,3,3)$) instead of $4^{m_1+m_2+m_3}$ assignments of labelled goods. Agent $i$ is
a vector $v_i\in\R^3_{\ge 0}$ of per-copy values, and $v_i(x)=v_i\cdot x$.

\paragraph{Linearity.} Removing a copy of type $t$ from $X_j$ lowers its value for agent $i$ by
$v_{it}$ whichever copy is removed. Hence $X$ is EFX in the strong form if and only if
\begin{equation}\label{eq:cond}
  v_i\cdot\bigl(X_i-X_j+e_t\bigr)\ \ge\ 0\qquad\text{for all } i\ne j \text{ and every type } t
  \text{ with } X_{jt}>0 .
\end{equation}
For a fixed allocation these are homogeneous linear inequalities with integer coefficients, each in
the values of a single agent. So the set of profiles at which $X$ is EFX is a product of $n$ closed
polyhedral cones in $\R^3$, one for each agent.

\paragraph{Boxes and leaves.} A \emph{box} is a product $R_1\times\dots\times R_n$ of closed
polyhedral cones $R_i\subseteq\R^3_{\ge 0}$, each given by its extreme rays, which are integer
vectors. An allocation $X$ \emph{certifies} the box if every condition \eqref{eq:cond} of agent $i$
holds at every extreme ray of $R_i$, for all $i$. A linear form that is nonnegative on the generators
of a cone is nonnegative on the cone, so $X$ is then EFX at every profile of the box.

\paragraph{The procedure.} Start with the box in which every $R_i$ is the whole orthant. For a box,
search for a certifying allocation (a depth-first search over the bundles of the agents, using the
conditions at all extreme rays). If one exists, the box becomes a leaf. Otherwise let $c_i$ be the
sum of the extreme rays of $R_i$, an integer vector in the interior of $R_i$ (every cone of a box has
nonempty interior: this is true for the orthant, and a proper cut keeps it true), and decide by exhaustive
search whether the integer instance $(c_1,\dots,c_n)$ has an EFX allocation. If it has none, it is a
counterexample, and the procedure stops and reports it. If it has one, say $X^0$, then, since $X^0$
does not certify the box, some condition $v_i\cdot d\ge 0$ of $X^0$ fails at an extreme ray of $R_i$
while it holds at $c_i$; the plane $v_i\cdot d=0$ therefore cuts $R_i$ properly, and the box is
replaced by the two boxes in which $R_i$ is replaced by $R_i\cap\{v\cdot d\ge 0\}$ and
$R_i\cap\{v\cdot d\le 0\}$. The two closed halves cover $R_i$, so the leaves always cover the whole
domain, including its boundaries: profiles with zeros, with ties, and with identical or proportional
agents lie in some leaf like any other profile.

\paragraph{Termination.} Every splitting plane has a normal of the form $x-y+e_t$ with $x,y$ bundles,
a finite set. After a cone has been split by a plane all its rays lie on one closed side, so along a
branch a cone is never split twice by the same plane. The depth is therefore bounded and the
procedure ends, either with a full tree of leaves or with a counterexample. It is a decision
procedure for each number of agents and each multiplicity vector. All arithmetic is in integers.

\section{Certificates and their verification}\label{sec:cert}

A certificate for $(n,m)$ is the binary tree produced by the procedure: an inner node records an
agent and an integer vector $d$, a leaf records an allocation. The search program is not trusted;
only its output is, and it is checked by two programs that share no code with the search or with
each other and use different methods, both using only the Python standard library and exact
integers.

\begin{itemize}
\item \emph{Checker 1 (extreme rays).} Regions are rebuilt from the splits as lists of half-spaces,
starting from the orthant. At a leaf the allocation is checked to be complete, and every condition
\eqref{eq:cond} is checked to be nonnegative on the region by computing the extreme rays of the cone
as cross products of pairs of constraint normals that satisfy all constraints.
\item \emph{Checker 2 (nonnegative combinations).} Regions are again lists of integer normals. At a
leaf, each condition vector $X_i-X_j+e_t$ is exhibited as a nonnegative combination of at most three
normals of agent $i$'s region, by exact Cramer's rule. No extreme rays and no assumption on the
dimension of the region are used. The search over triples is complete, by Farkas' lemma and
Carath\'eodory's theorem, so this checker rejects only when the condition really fails somewhere on
the region.
\end{itemize}
Both accept all 186 certificates. Table~\ref{tab:cert} gives the sizes. In total the certificates
have $8{,}446{,}426$ leaves and $223{,}144{,}510$ conditions. Fourteen of the trees are a single leaf:
the thirteen with at most as many goods as agents, where everybody receives at most one good, and
$m=(4,4,4)$ for four agents, where everybody receives one good of each type. As a test of the reading
of the certificate format, not as part of the proof, $81{,}300$ rational profiles (many placed on
splitting planes, with zeros, with identical agents, with agents who value nothing, and with equal
types) were located in the trees of 107 of the certificates, and at every leaf reached the allocation
was expanded into individual goods and checked good by good: all pass. On 40 single alterations of the
$(4,3,3)$ certificate for four agents Checker~2 rejects 37; the other three are still valid
certificates, and Checker~1 agrees on them.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrrr}
\toprule
 & & \multicolumn{2}{c}{four agents} & \multicolumn{2}{c}{five agents} & \multicolumn{2}{c}{six agents}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(lr){7-8}
goods & vectors & leaves & largest tree & leaves & largest tree & leaves & largest tree\\
\midrule
3 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
4 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
5 & 2 & 86 & 63 & 2 & 1 & 2 & 1\\
6 & 3 & 888 & 546 & 490 & 293 & 3 & 1\\
7 & 4 & 2{,}933 & 1{,}779 & 7{,}325 & 5{,}011 & 1{,}992 & 1{,}013\\
8 & 5 & 9{,}088 & 3{,}501 & 24{,}853 & 11{,}534 & 54{,}659 & 34{,}861\\
9 & 7 & 38{,}134 & 11{,}960 & 88{,}646 & 33{,}834 & 214{,}489 & 70{,}284\\
10 & 8 & 62{,}747 & 15{,}133 & 194{,}695 & 53{,}229 & 672{,}698 & 290{,}070\\
11 & 10 & 139{,}976 & 21{,}459 & 659{,}018 & 150{,}288 &  & \\
12 & 12 & 322{,}765 & 52{,}908 & 1{,}492{,}300 & 234{,}844 &  & \\
13 & 14 & 739{,}487 & 89{,}498 &  &  &  & \\
14 & 16 & 1{,}314{,}019 & 149{,}351 &  &  &  & \\
15 & 19 & 2{,}405{,}125 & 333{,}758 &  &  &  & \\
\midrule
\multicolumn{2}{l}{certificates} & 102 & & 53 & & 31 & \\
\multicolumn{2}{l}{leaves in total} & 5{,}035{,}250 & & 2{,}467{,}331 & & 943{,}845 & \\
\bottomrule
\end{tabular}
\caption{The 186 certificates by number of goods. ``Vectors'' is the number of ways of writing the
number of goods as $m_1\ge m_2\ge m_3\ge 1$; it does not depend on the number of agents. ``Leaves'' is
the total over these vectors, ``largest tree'' the largest single certificate. All certificates are
accepted by both checkers.}\label{tab:cert}
\end{table}

Each search ran on one processor core and took between a few seconds and 53 minutes, about thirteen
hours of processor time in total; checking all certificates with Checker~2 took about seventy minutes
on one core of a machine that was running other jobs. The slowest search was $m=(5,5,5)$ with four
agents, which also has the largest tree ($333{,}758$ leaves).

\section{Validation on chores}

For chores (costs instead of values) the EFX conditions are again linear in each agent's own costs,
and the same procedure applies. He and Tao \cite{HT26} gave an instance with four agents and thirteen
chores of three types, with multiplicities $(3,5,5)$ and costs $(20,1,7)$ for two agents and
$(20,7,1)$ for the other two, that has no EFX allocation. Run on four agents and multiplicities
$(3,5,5)$ without being given this instance, the procedure stops after $99{,}433$ boxes at the integer
profile $(20,1,7),(20,1,7),(20,7,1),(20,7,1)$ and reports that it has no EFX allocation; an
independent enumeration of all $62{,}720$ type-count allocations confirms this, each with a named
violated condition. So the procedure can find a counterexample of this shape, and its negative
answers for goods carry information. A search over small integer values would not have found it in
the following family. Take costs $(r,1,q)$ for two agents and $(r,q,1)$ for the other two, with multiplicities
$(a,s,s)$, $a\in\{2,3,4\}$, $s\in\{3,4,5,6\}$, and integers $2\le q\le 12$, $1\le r\le 40$: of these
$5{,}280$ instances, each decided by exhaustive search, $32$ have no EFX allocation, $21$ with
multiplicities $(3,5,5)$ and $11$ with $(3,6,6)$; in all of them $r\ge 20$, and the one with the
smallest $r$ is the instance of He and Tao ($q=7$, $r=20$). The script and its output are in the
verification folder.

\section{What a proof for all sizes would need, and where a counterexample would lie}

\paragraph{No uniform rule was found.} The trees grow quickly with the number of goods: for four
agents the largest tree has $15{,}133$ leaves at ten goods and $333{,}758$ at fifteen
(Table~\ref{tab:cert}). Giving every agent the same
number of copies of each type and distributing the remainder does not work in general: when every
bundle contains every type, the conditions read $v_i\cdot(Y_j-Y_i)\le\min_t v_{it}$ for the deviations
$Y_i$ from the common part, and for a single extra good of type~1 this fails as soon as another agent
does not have type~1 among her least valued types.

\paragraph{Two regimes.} When the values of the three types are within a bounded ratio of each
other and every type has many copies, one can look for allocations of the form common part plus
bounded integer deviations, with column sums congruent to $m$ modulo $n$; for these the common part
cancels. If such allocations suffice, one certificate per residue class would cover all sufficiently
large multiplicity vectors in that class for bounded-ratio profiles. This is a working hypothesis
and work in progress; nothing of it is claimed here. When one type is worth more to an agent than all
copies of another type, exchanges of a few goods cannot repair envy, and EFX is obtained instead
through the supports of the bundles (a bundle consisting only of dear goods may be envied by a whole
dear good, since the good that is removed is itself dear). The shape of these allocations depends on
the multiplicities, and we have no argument that covers this regime for all sizes.

\paragraph{Where a counterexample would lie.} The instance of He and Tao lies in the second regime
(the dear chore costs more than all five cheapest chores together). It has four agents but only two
distinct cost vectors, and for goods this cannot happen: by the theorem of Prakash~HV, Ghosal, Nimbhorkar and
Varma \cite{HV25}, EFX allocations exist whenever the agents have at most three distinct additive
valuations. A four-agent counterexample for goods would therefore need four pairwise non-proportional
agents. The set of profiles without an EFX allocation is open, so if it is nonempty it contains such
profiles. At the sizes of Theorem~\ref{thm:main} the verified certificates show that there is no
counterexample. A counterexample with three types of goods would refute
the EFX conjecture for additive valuations; a proof for three types would be a narrower result.

\section{What is not established}

\begin{itemize}
\item Existence for all multiplicity vectors, even for four agents and three types.
\item Anything about EFX together with Pareto optimality.
\item A proof in a proof assistant. The trust base is the two checkers (a few hundred lines of Python
each) and the argument of Section~\ref{sec:cert}.
\item Novelty beyond a bounded search. We found no statement covering three types of goods beyond
nine goods for four agents, or beyond $n+3$ goods for five or six agents, in the papers cited here, in the
public proof repositories we know of, or by searching code hosting sites for the relevant phrases
and arXiv numbers. Papers citing \cite{GMV23} or \cite{DDIS26} were not searched systematically.
\item Peer review. The mathematics of the method was checked by an independent AI-assisted reading,
step by step, and all certificates were re-verified by an independently written program; the results
have not yet been peer reviewed.
\end{itemize}

\paragraph{Reproducibility.} The certificates, both checkers, the search program and a manifest
with hashes accompany this note; the commands and expected outputs are in the README of the
verification folder.

\section*{How this work was carried out}

This work was carried out by the author with extensive use of the AI system Claude (Anthropic) and his own tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The
author chose the problem, directed the work at each stage, decided which results to pursue, set the
standards of verification, and required independent re-derivations, exact computations and
adversarial readings before a claim was kept. Under that direction the AI system was used to derive
and check proofs, to write the programs, to run the computations and to draft the text. The author is responsible for the content
and for any errors. The results have not yet been peer reviewed.

\end{document}